\documentclass[11pt]{amsart}

\usepackage{amssymb,verbatim}
\usepackage{amsmath,amsfonts}
\usepackage[mathscr]{euscript} 
\usepackage{amsthm}
\usepackage{tikz,hyperref}
\usetikzlibrary{arrows.meta}
\definecolor{darkblue}{rgb}{0,0,.7}
\hypersetup{colorlinks=true,citecolor=darkblue,linkcolor=darkblue,urlcolor=darkblue}
\newcommand{\defn}[1]{\emph{\color{darkblue}#1}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\tr}{\operatorname{tr}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\title[Integer realizations of triangulations]{Integer realizations of triangulations\\ on a polynomial grid}
\author{Igor Pak}
\address[Igor Pak]{Department of Mathematics, UCLA, Los Angeles, CA 90095.}
\email{\texttt{pak@math.ucla.edu}}
\date{December 23, 2026}
\begin{document}
\begin{abstract}
Every triangulation of the sphere on $n$ vertices has a convex realization with integer vertices in a cube of side $O(n^{13.495})$. This proves the conjecture of Pak and Wilson. We also give bounds for rectangular boxes. In the other direction, we exhibit stacked triangulations of maximum degree six for which the minimum cube side is $\Theta(n^{3/2})$. The upper bound combines a balanced partition from a Schnyder wood, an estimate for the face areas of a weighted Tutte drawing, and simultaneous rounding of the three coordinates.
\end{abstract}
\maketitle
\vskip-1.15cm
\section{Introduction}

\subsection{Main result}
Steinitz's theorem states that the graphs of convex three-dimensional polytopes are precisely the simple $3$-connected planar graphs. Every such graph has a realization with integer vertex coordinates~\cite{SR34,Zie95}. The \defn{quantitative Steinitz problem} asks how large the coordinates need to be as a function of the number of vertices. Ziegler \cite[Problem~4.16*]{Zie95}, see also \cite[Problem~3]{Zie13}, asked whether a polynomial bound suffices. For simplicial polytopes, the conjecture was made explicitly by Pak and Wilson \cite[Section~6.1]{PW17}.

A \defn{triangulation} is a simple graph cellularly embedded in the sphere with all faces triangular. We always assume $n\geq 4$. An \defn{integer convex realization} is a convex $3$-polytope with integer vertices whose boundary complex is isomorphic to the given triangulation.

\begin{theorem}\label{thm:main}
Every triangulation on $n$ vertices has an integer convex realization in a cube of side
\[
                              O(n^{13.495}).
\]
More generally, let $12.1455<\alpha\le\beta\le\gamma$. There is an integer convex realization in
\[
           [0,Cn^\alpha]\times[0,Cn^\beta]\times[0,Cn^\gamma]
\]
whenever
\begin{equation}\label{eq:boxes}
         \alpha+\beta+\gamma\ge40.485\qquad\text{or}\qquad\gamma\ge15.194.
\end{equation}
Here $C$ depends only on the exponents. For fixed rational exponents the construction takes polynomial time.
\end{theorem}

The cube minimizes the largest exponent in~\eqref{eq:boxes}. At this minimum all three exponents are equal. If one allows a larger third coordinate, the same construction gives, for example,
\[
 (\alpha,\beta,\gamma)=(13,13.5,13.985),\qquad
 (12.5,13.5,14.485),\qquad (12.3,12.3,15.194).
\]
The last box requires only rounding along a forest.

For a lower bound, let $G_n$ be the third power of a path. Its vertices are $1,\ldots,n$, with $i$ and $j$ adjacent if $1\le |i-j|\le3$. Starting with a tetrahedron on $1,2,3,4$, stack each new vertex $i$ on the face $i-3,i-2,i-1$. This gives a triangulation with graph $G_n$.

\begin{theorem}\label{thm:lower}
Every integer convex realization of $G_n$ of volume $V$ and diameter $D$ satisfies
\[
                             VD=\Omega(n^6).
\]
In particular, the minimum side length of a cube containing such a realization is $\Theta(n^{3/2})$.
\end{theorem}

Thus if $L(n)$ is the least cube side sufficient for every triangulation on $n$ vertices, then
\[
                    n^{3/2}\ll L(n)\ll n^{13.495}.
\]
Here and below $f\ll g$ means $f\le c g$ for an absolute constant $c$, and $f\asymp g$ means that both inequalities hold. We prove Theorem~\ref{thm:lower} independently in Section~\ref{sec:lower}.

\subsection{Previous work}
Onn and Sturmfels~\cite{OS94} gave the first explicit general bound. The early algorithmic work includes Hopcroft and Kahn~\cite{HK92}, Eades and Garvan~\cite{EG95} and Chrobak, Goodrich and Tamassia~\cite{CGT96}. Richter-Gebert~\cite{RG96} obtained a singly exponential bound when the graph has a triangular face. For triangulations, Das and Goodrich~\cite{DG97} gave a different, incremental construction.

Rib\'o Mor, Rote and Schulz~\cite{RRS11} obtained the singly exponential bound for arbitrary $3$-polytopes. Their estimates involve the number of spanning trees of a planar graph. Improving the tree count in the case of girth at least five, Buchin and Schulz~\cite{BS10} obtained the general coordinate bound $O(147.7^n)$. For stacked $3$-polytopes Demaine and Schulz~\cite{DS17} gave a polynomial bound. Igamberdiev and Schulz~\cite{IS16} proved a polynomial bound for their duals, the truncated polytopes. We return to their duality theorem in Section~\ref{sec:dual}.

It is instructive to consider the coordinates separately. For an arbitrary $3$-polytope, Schulz~\cite{Sch11} obtained an integer realization with distinct first coordinates in $[0,2(n-2)]$. For triangulations, Pak and Wilson~\cite{PW17} bounded the first two coordinates by $4n^3$ and $8n^5$, respectively, and the third by $(500n^8)^{\tau(G)}$, where $\tau(G)$ is the shedding diameter. More recently, Pak~\cite{Pak26} obtained the uniform bound $n^{O(\log n)}$. Theorem~\ref{thm:main} gives up some of the control of the first two coordinates in~\cite{PW17} to make the third polynomial as well.

\subsection{Outline of the proof}
We follow the approach in~\cite{Pak26,MS26}. The essential step is to draw the graph in a fixed triangle so that the drawing can be lifted to a convex surface and no face is too small. We prove the following quantitative version. Throughout, the \defn{doubled area} of a triangle is twice its Euclidean area.

\begin{theorem}\label{thm:area}
Fix any outer face and map it to the triangle with vertices $(0,0),(1,0),(0,1)$. There is a weighted Tutte drawing with all interior edge weights at least one and all bounded faces of doubled area at least $n^{-7.097}$. After omitting the outer edges and eliminating the interior vertices, the three remaining edge weights sum to at most $8(n-3)$.
\end{theorem}

The choice of weights matters. For example, Di Battista and Frati~\cite[Theorem~2]{DF25} exhibit barycentric drawings with exponentially small resolution, using graphs of Eades and Garvan~\cite{EG95}. Their result concerns prescribed coefficients. In Theorem~\ref{thm:area} we choose symmetric edge weights to suit the triangulation.

To prove Theorem~\ref{thm:area}, we cut the graph along three paths from a vertex to the outer face. Sperner's lemma allows us to leave strictly fewer than half the vertices in each component. For this we sometimes introduce a temporary vertex in a face. The area estimate follows by routing the three vertices of a face to the boundary. On each piece we need to count only the ways to cut a tree into two or three components.

We give the rounding argument in Sections~\ref{sec:round} and~\ref{sec:shear}. When $\gamma\ge15.194$, Section~\ref{sec:round} suffices. To reduce the height we also make a shear before rounding to the integer lattice.

\subsection{Attribution}
The construction by tripods and recursive assignment of masses originate in the AI-generated proof posted by Marcos Mart\'in Salvador~\cite{MS26}, building on~\cite{Pak26}. The repository reports a Lean formalization with exponent $2281$. The separator, forest estimates and rounding argument used to obtain~\eqref{eq:boxes} are given below.
\section{Schnyder woods and a recursive partition}

Fix a face of the triangulation $G=(V,E)$ and make it the outer face, with vertices $a_0,a_1,a_2$ in counterclockwise order. Write $B=\{a_0,a_1,a_2\}$, and call the vertices and edges not on the outer face interior. Thus $|E|=3n-6$, and there are $2n-5$ bounded faces.

\subsection{Schnyder paths}
Recall that a \defn{Schnyder wood} is an orientation and coloring of the interior edges in three colors $0,1,2$. Each interior vertex has one outgoing edge of each color. These occur in the same cyclic order at all vertices. Edges entering a vertex in color $i$ are between its two outgoing edges of the other colors, in the sector not containing its outgoing edge of color $i$. Every interior edge incident with $a_i$ enters $a_i$ and has color $i$.

By the classical results of Schnyder \cite{Sch89,Sch90}, every plane triangulation has a Schnyder wood, constructible in polynomial time. Each color forms a directed tree on the interior vertices and the corresponding outer vertex. Moreover, if the edges of two colors are reversed, the resulting digraph is acyclic. We use these properties throughout.

For an interior vertex $v$, let $P_i(v)$ be its directed path of color $i$ to $a_i$. A topological order of the acyclic digraph obtained by retaining color $i$ and reversing the other two colors is denoted by $<_i$. Thus along a path of color $i$ the order $<_i$ increases and the other two orders decrease. In particular, $P_0(v),P_1(v),P_2(v)$ have only $v$ in common, since a second common vertex would give a cycle in the orientation retaining one of their colors.

Let $L(v)$ be the union of these three paths, including the outer vertices. Their union divides the disk into three regions. Denote by $S_i(v)$ the set of vertices strictly in the region bounded by $P_j(v)$, $P_k(v)$ and the outer edge $a_ja_k$, where $\{i,j,k\}=\{0,1,2\}$. Thus
\begin{equation}\label{eq:partition}
 V=L(v)\,\sqcup\,S_0(v)\,\sqcup\,S_1(v)\,\sqcup\,S_2(v),
\end{equation}
and no edge joins distinct sets $S_i(v)$ and $S_j(v)$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0,>=Latex,thick]
\coordinate (a0) at (0,3.2); \coordinate (a1) at (-2.85,-1.25); \coordinate (a2) at (2.85,-1.25); \coordinate (v) at (0,.25);
\draw[gray!70] (a0)--(a1)--(a2)--cycle;
\draw[blue!75!black,-{Latex[length=2mm]}] (v)--(-.22,1.3)--(a0);
\draw[red!75!black,-{Latex[length=2mm]}] (v)--(-1.12,-.05)--(a1);
\draw[green!45!black,-{Latex[length=2mm]}] (v)--(1.05,-.27)--(a2);
\fill (v) circle (2pt) node[below=3pt] {$v$};
\foreach \p/\pos/\lab in {a0/above/a_0,a1/below left/a_1,a2/below right/a_2}{\fill (\p) circle (2pt) node[\pos] {$\lab$};}
\foreach \x/\y in {-.22/1.3,-1.12/-.05,1.05/-.27}{\fill (\x,\y) circle (1.7pt);}
\node at (0,-.83) {$S_0(v)$}; \node at (1.03,1.12) {$S_1(v)$}; \node at (-1.12,1.05) {$S_2(v)$};
\end{tikzpicture}
\caption{The three Schnyder paths from $v$ and the corresponding regions.}
\label{fig:sectors}
\end{figure}

\subsection{A separator}
Temporarily insert a new vertex in every bounded face and join it to its corners. Direct these three edges away from the new vertex. Each corner prescribes the incoming color in the angle containing the face. These colors occur in cyclic order, since along each side the corner colors advance by one modulo three, by the local rule (also at an outer edge). This extends the Schnyder wood. We refer to the vertices of $G$ as \defn{original} vertices.

We use two elementary properties of the three sectors.
\begin{enumerate}
\item A monochromatic path starting in $S_i(v)$ cannot return after leaving. Of the three paths starting at any interior vertex outside $S_i(v)$, at most one can enter it.
\item If $u\to v$ has color $i$ and $v$ is interior, then $S_i(u)\subseteq S_i(v)$.
\end{enumerate}
Indeed, along $P_j(v)$, for $j\ne i$, the side facing $S_i(v)$ contains the outgoing edge of the third color $k$ and the incoming edges of color $i$. It contains neither the outgoing edge of color $i$ nor incoming edges of color $k$. Thus a path of color $j$ from inside first meets the boundary on $P_j(v)$ and follows it. A path of color $i$ reaching either boundary path exits and cannot enter again. This proves the first assertion for paths starting inside. From another sector only the color opposite that sector can escape its closure, and from a boundary path only one outgoing edge can enter. For (2), the paths of the other two colors from $v$ start on opposite sides of $P_i(u)$ and remain in the closures of the two sectors incident to that path, by the same rule. Neither can cut through $S_i(u)$.

\begin{lemma}\label{lem:sep}
Let $X$ be a connected set of interior vertices containing $s>0$ original vertices. There is an interior vertex $v$, possibly outside $X$, such that each $S_i(v)$ contains strictly fewer than $s/2$ original vertices of $X$.
\end{lemma}
\begin{proof}
Try the original interior vertices first. If all fail, label each by the index of a sector containing at least $s/2$ original vertices of $X$. This label is unique. Indeed, the paths from an original vertex use only original vertices. If $L(v)$ meets $X$ it removes one of these, while otherwise $X$ lies in one sector. Give $a_i$ label $i$. By Sperner's lemma some original bounded face has three different labels.

Take its inserted vertex $v$ and write $v_i$ for the corner reached in color $i$. We claim that $S_i(v)$ works for each $i$. If the opposite edge is outer, this sector contains no original vertex. Otherwise suppose, interchanging $j,k$ if necessary, that $v_j\to v_k$. Its color is $k$ since at $v_k$ it is consecutive with the incoming edge from $v$. Thus $S_i(v)$ and $S_i(v_j)$ contain the same original vertices, their boundaries differing only across the chosen face. If $S_i(v)$ were too large, $v_j$ would have label $i$. So would $v_i$, by (2) or the outer labeling. This is impossible.
\end{proof}

\subsection{The partition}
Start with the components off $B$. In a current component $X$ apply Lemma~\ref{lem:sep}, delete $Q=X\cap L(v)$ and recurse on the remaining components containing original vertices. For $s=1$ use the unique original vertex as center. Each child has at most $\lfloor(s-1)/2\rfloor$ original vertices. A chain of $d$ pieces, the last chosen in a component with $s$ original vertices, therefore satisfies
\begin{equation}\label{eq:depth}
                     n-2\ \ge\ 2^{d-1}(s+1).
\end{equation}

There are just two types of pieces. Include the first vertex outside $X$ at each exit as an \defn{end}, which we do not count in $Q$.
\begin{itemize}
\item If $v\in X$, we have a \defn{tripod} consisting of three legs from $v$ to their ends.
\item Otherwise we have a \defn{segment} on a single monochromatic path, including as ends the vertices just before entry and just after exit.
\end{itemize}
To see this, $X$ is a component of an intersection of open ancestral sectors. By (1) each path meets $X$ in an interval, and if $v$ violates a sector condition only one path can enter. If $v$ satisfies all the conditions but belongs to a different component, no path can reach $X$. At least one path meets $X$ by connectedness and the strict size bound.

All ends are outer or belong to ancestral pieces. In fact any neighbor outside $X$ has this property. No end can be an inserted vertex, since such a vertex has no incoming edges and an ancestral inserted center has already removed all its then available neighbors. Keep only the inserted vertices used as centers, deleting the others. The resulting triangulation is denoted by $\widehat G$.

\subsection{Routing}
In the following, a leg includes both endpoints, and a segment counts as a single leg. Distinct legs meet at most once. Indeed they are edge-disjoint, and two paths of the same color coincide after meeting. Two paths of different colors cannot meet twice, by the three orders above.
\begin{lemma}\label{lem:path}
A monochromatic path contains no three vertices forming a triangle. Also, for any interior $v$ and any $b_i\in P_i(v)\setminus\{v\}$, the three vertices $b_0,b_1,b_2$ do not all belong to one monochromatic path.
\end{lemma}
\begin{proof}
If $x,y,z$ occur in this order on a path of color $i$, the edge $xz$, if present, must also have color $i$. Indeed, in $<_i$ we have $x<_i z$, whereas in each other order $z<x$. These comparisons force the edge to be oriented $x\to z$ in color $i$, contradicting the unique outgoing edge from $x$ in that color. (The path has only one outer vertex, so $xz$ cannot be an outer edge.)

For the second assertion, suppose all $b_i$ lie on a path of color $i$. Then the orders $<_j$ and $<_k$ must agree on their relative order along the path. But $b_k<_j v<_j b_j$ and $b_j<_k v<_k b_k$, a contradiction.
\end{proof}

Call a triple of distinct original vertices \defn{admissible} if its interior vertices occur on one chain of pieces and no leg contains the triple. Every original face is admissible by Lemma~\ref{lem:path}, since adjacent vertices cannot belong to incomparable pieces.

\begin{lemma}\label{lem:climb}
Let $Q$ be the deepest piece meeting an admissible triple $F\ne B$. The vertices in $F\cap Q$ can be moved along disjoint paths in the piece to distinct ends so that the resulting triple $F'$ is admissible.
\end{lemma}
\begin{proof}
Only distinctness and the condition on legs need checking. No other leg contains all the ends, by Lemma~\ref{lem:path} for a tripod and the intersection property for a segment.

If just one vertex moves, avoid the leg containing the two stationary vertices, if any. Otherwise avoid those vertices themselves. For a segment the stationary vertices cannot be its two ends, by admissibility. If two vertices move on a segment, send them to the two ends in order. The stationary vertex cannot be an end.

Now let $Q$ be a tripod. If all three vertices move, use all three ends. Send each directly along its leg whenever possible. If two share a leg send the outer one directly and the inner one through the center to the unused end. A vertex at the center can use any free leg.

Suppose two vertices move and $q$ stays put. If they lie on distinct legs away from the center, any two ends are possible. If $q$ is an end take the other two. Otherwise at least one pair works, since two bad pairs sharing an end would force all three ends onto the unique leg through that end and $q$.

Finally, if both moving vertices lie on one leg, possibly including the center, its end $b$ differs from $q$. Send the outer vertex to $b$ and the other through the center. Of the two remaining ends, take one different from $q$ that avoids the leg through $b,q$, if such a leg exists.
\end{proof}

Iterating gives three disjoint paths from the face to $B$, allowing paths of length zero. Indeed, each step uses only vertices in the current piece and the new endpoints. All subsequent pieces are strictly higher in the chain.

\section{Conductances and elimination}\label{sec:weights}

\subsection{Masses}
Write $N=n-3$. Give each interior edge outside the pieces conductance one and let $d_0(x)$ count these edges at $x$. Give each original interior vertex mass $12+d_0(x)$, each outer vertex mass $d_0(x)$ and each inserted center mass zero. The total mass is at most $16N$. Indeed, with $a$ inserted centers there are $3(N+a)$ interior edges. The pieces use at least $N+a+2a$ edges, since a tripod uses two more edges than its number of vertices excluding ends.

Process descendants before ancestors. Write $m(x)$ for the mass at $x$ when its piece is processed and $m=\sum_{x\in Q}m(x)$ for the mass of that piece. Transfer all this mass to its ends. For a segment divide it equally. For a tripod let $X_i$ be the fraction of $m$ strictly inside leg $i$, excluding the center and end. Divide the center fraction equally among the $X_i$ to obtain $Y_i$ with $\sum_iY_i=1$. Send to end $i$ the amount
\begin{equation}\label{eq:transfer}
                      \lambda_i m,\qquad \lambda_i=(1+Y_i)/4.
\end{equation}
For a piece consisting of a single original center this gives equal shares. Write $m(a_i)$ for the final outer masses.

\subsection{Resistance along a leg}
Measure position on each leg from 0 to 1, starting at the center, or from either end for a segment. Partition $[0,1]$ in order into intervals proportional to the masses strictly inside the leg. If there are no such vertices only the endpoints are needed. For an interval of midpoint $t$, put its vertex at position $s=p+bt$. Give each edge resistance equal to its length in this coordinate times $\kappa/m$, and conductance equal to the reciprocal resistance. We take
\[
\begin{array}{c|ccc}
 &p&b&\kappa\\ \hline
 \text{segment}&1/4&1/2&8\\
 \text{tripod}&.23584&.57830&3.4396
\end{array}
\]
For a tripod consisting of a single original center use $\kappa=3$. For every other tripod make the following adjustment. If $\min_i X_i\le .12$, select a leg attaining this minimum. Multiply all three leg resistances by $H_0=1.0054$, then divide the selected leg resistance by $r=1.12$. This increases the probability that the selected leg remains intact when the tripod is cut. We will see that this helps precisely when the other two legs carry nearly all the mass.

All conductances are at least one since $m\ge12$. All terminating decimals in the proof are exact rationals.

The margins $p$ and $1-p-b$ control the probability of cutting off a single vertex. The middle interval controls the probability of separating two vertices. We want $\kappa$ as small as possible subject to the next lemma, since the determinant estimate increases with $\kappa$.

\subsection{Elimination}
The energy of a real function $\phi$ is $\sum c_{xy}(\phi(x)-\phi(y))^2$, summed over unordered edges. Eliminating vertices means minimizing this energy with all remaining values fixed. Eliminating one vertex with incident conductances $c_i$ adds conductance $c_i c_j/\sum c_k$ between neighbors $i,j$, by completing the square. Thus elimination preserves nonnegative conductances and amounts to taking a Schur complement. This operation is also called \defn{Kron reduction}, see~\cite{DB13}.

\begin{lemma}\label{lem:elim}
Eliminate pieces in the order used for mass transfers, omitting outer edges. At each remaining vertex the weighted degree outside the remaining pieces is at most its current mass.
\end{lemma}
\begin{proof}
This holds initially. When eliminating $Q$, omit all other remaining piece edges, which are unaffected. The resulting degree at a remaining vertex $b$ is the minimum energy with value one at $b$ and zero at all other remaining vertices. The zero extension proves the assertion at a nonend. At a segment end or a single-center tripod end the same extension costs at most the old outside degree plus the transfer, by the last edge resistance.

Consider end $i$ of an ordinary tripod. We bound its degree by testing a function which is one at this end and zero at the other ends. Put $c=.18932$ at the center. On the two other legs use
\[
      U(s)=c(1-s)(1-.24618s).
\]
On leg $i$ use the function $W$ given on the middle interval by
\[
 W(p+bt)=F(t):=.29629+.26592t+.12486t^2+.07427t^3
                \qquad(0\le t\le1),
\]
and interpolate linearly on the two margins. These polynomials allow a direct check of the energy bound. By Cauchy--Schwarz the cost of sampling the functions on the legs, divided by $m$, is at most $D/\kappa$, where
\[
 D=2\int_0^1 U'(s)^2\,ds+\frac{(F(0)-c)^2}{p}
       +\frac1b\int_0^1 F'(t)^2\,dt+\frac{(1-F(1))^2}{1-p-b}<.834741.
\]
Outside the legs, the cost is at most the old outside degree at the end plus $\sum_{x\in Q}m(x)\phi(x)^2$, where $\phi$ is the test function. Indeed all values are nonnegative. The squares of $F(t)$ and $U(p+bt)$ are convex on $[0,1]$. Thus their mass averages on the open legs are bounded by their integrals, by the midpoint rule. Direct integration gives
\[
 \int_0^1 U(p+bt)^2\,dt<.007313,\qquad
 \int_0^1 F(t)^2\,dt<.257313.
\]
Writing $C_0$ for the center mass fraction, the increase divided by $m$ is therefore at most
\[
 \frac{.834741}{3.4396}+.007313+.25X_i+(c^2-.007313)C_0
       \le \frac{1+X_i+C_0/3}{4}=\lambda_i.
\]
It remains to check the adjustment. At an unselected end the numerator $D$ increases by at most $.12c^2(1+.24618^2/3)<.00439$ and the denominator is multiplied by $H_0$. Since $(.834741+.00439)/H_0<.834741$, the same bound holds.

At the selected end use instead
\[
 c=.267,\quad U(s)=c(1-s)(1-.3966s),\qquad F(t)=.4156+.4241t.
\]
Write $I=\int_0^1 U(p+bt)^2\,dt$, $J=\int_0^1 F(t)^2\,dt$. The leg cost divided by $m$ is bounded by
\[
 B_* = \frac{2c^2(1+.3966^2/3)+r\big((.4156-c)^2/p+.4241^2/b+.1603^2/(1-p-b)\big)}
 {3.4396H_0}.
\]
Direct substitution gives $B_*+I<.232$ and $B_*+.88 I+.12 J<.2795$. By linearity, $B_*+(1-X_i)I+X_iJ\le(1+X_i)/4$ throughout $[0,.12]$. The center adds at most $c^2C_0<C_0/12$ when $C_0>0$. This proves the induction.
\end{proof}
\section{Spanning forests and areas}
Write $\widehat E$ for the edges of $\widehat G$. Place the three outer vertices at $(0,0),(1,0),(0,1)$ in their cyclic order, and write $\Omega$ for this triangle. For positive conductances $c=(c_e:e\in\widehat E)$, the \defn{Tutte drawing} $p=p(c)$ is defined by the equilibrium equations
\begin{equation}\label{eq:tutte}
 \sum_{y:\,xy\in\widehat E}c_{xy}(p_y-p_x)=0\qquad(x\notin B).
\end{equation}
The solution uniquely minimizes, subject to the boundary conditions, the quadratic energy $\sum_{xy\in\widehat E}c_{xy}\|p_x-p_y\|^2$. The Dirichlet matrix is positive definite since $G$ is connected. By Tutte's theorem \cite{Tut63}, this drawing is a straight-line embedding triangulating $\Omega$. If $f=(u,v,w)$ is a counterclockwise bounded face of the original graph $G$, let
\[
 \Delta_f(c)=\det(p_v-p_u,p_w-p_u)>0
\]
be its doubled area. This is positive even if the face was subdivided, since it is then the sum of three positive doubled areas.

\subsection{A comparison lemma}
Rib\'o Mor, Rote and Schulz~\cite[Section~3]{RRS11} use rooted spanning forests to control denominators. Here we use the probability of a prescribed connection to bound an area from below.

For a graph with specified roots, consider spanning forests with exactly one root in each component. Give a forest probability proportional to the product of its edge conductances. Write $L$ for the weighted Laplacian with root rows and columns deleted. By the matrix-tree theorem, see also~\cite{Cha82}, the normalizing sum is $\det L$. Indeed, identify the roots and apply the ordinary spanning tree formula.

\begin{lemma}\label{lem:area}
Let $P$ be the union of three disjoint paths joining the vertices of $f$ to distinct outer vertices. For a random forest $T$ rooted at $B$,
\[
                    \Delta_f(c)\ \ge\ \Pr[P\subseteq T].
\]
\end{lemma}
\begin{proof}
The product $\Delta_f(c)\det L$ is affine in each conductance separately. To see this, let $A$ be the interior-to-boundary block of the full Laplacian. The matrix of barycentric coordinates has interior rows $-L^{-1}A$ and boundary rows $I_3$. If $(E,F)$ selects the three vertices of $f$ in cyclic order, the block determinant formula gives
\[
 \det\begin{pmatrix}L&A\\ E&F\end{pmatrix}
       =\det L\,\det(F-EL^{-1}A)=\det L\,\Delta_f(c).
\]
Each edge contributes a matrix of rank at most one. All coefficients are nonnegative, since the determinant is positive for all positive conductances. Indeed, set the variables outside a given monomial to zero by continuity and let the remaining variables grow together.

Multiply conductances on $P$ by $s$. As $s\to\infty$, the area tends to one in our normalization. A trial drawing constant on each path has bounded energy, so in the minimizing drawing every path collapses to its outer endpoint. Comparing coefficients of $s^{|P|}$ in the two determinants now proves the claim. In $\det L$ this coefficient is the total weight of forests containing $P$, and in the numerator it is bounded by the value at $s=1$.
\end{proof}

\subsection{One piece at a time}
Fix the paths constructed in Lemma~\ref{lem:climb}. Require their edges piece by piece in reverse order of routing, starting nearest the outer face. In the current piece $Q$, write $J$ for the required edges and let $T_Q$ denote the forest on the piece alone rooted at its ends. There are two costs to estimate. The first is the cost of removing all interactions with the rest of the graph. The second is the probability of choosing the correct cuts on the piece itself.

\begin{lemma}\label{lem:local}
Let $L_0$ be the Dirichlet matrix of the piece with its ends grounded, and $D=\operatorname{diag}(m(x):x\in Q)$. Conditionally on all earlier required edges, the probability of including $J$ is at least
\[
       \Pr[J\subseteq T_Q]/R_Q,\qquad
       R_Q=\det(I+D^{1/2}L_0^{-1}D^{1/2}).
\]
\end{lemma}
\begin{proof}
First eliminate all pieces preceding $Q$ in the elimination order of Lemma~\ref{lem:elim}. This preserves the joint inclusion probabilities of the edges in $J$ and the already required edges. Indeed, none of these edges touches an eliminated vertex. In the determinant of the Dirichlet matrix the eliminated block contributes a factor independent of their weights, so extracting coefficients in these weights gives the same probabilities. Keep added parallel edges separate.
Identify the roots and contract the edges already required. This gives the conditional tree distribution, since their weights cancel. All previously required edges lie outside $Q$. Identify all vertices remaining outside $Q$ to a single root. This can only decrease the inclusion probability for $J$. Indeed, require the edges one at a time and contract each after inclusion. For an edge of weight $c$ with incidence column $b$ (root entry omitted), its inclusion probability is
\[
     \frac{c}{\det L}\frac{\partial\det L}{\partial c}
          = c\,b^{\mathsf T}L^{-1}b,
\]
since $\partial L/\partial c=bb^{\mathsf T}$. The quadratic form is the voltage drop under unit current between the endpoints, i.e., their effective resistance. Identifying vertices decreases this resistance, by the minimum energy principle. For the general formula for joint inclusion probabilities see Burton and Pemantle~\cite{BP93}. The required edges remain acyclic after identification since each path in $Q$ reaches just one end.

The grounded matrix now has form $L_0+H$, where $H$ accounts for the extra edges. Adding these edges can only increase the numerator of the inclusion probability. The denominator is at most $\det(L_0+D)$. Indeed $H$ has nonpositive off-diagonal entries and diagonal bounded by $D$, by Lemma~\ref{lem:elim}. Interpolate linearly from $L_0+H$ to $L_0+D$. Throughout, the inverse is entrywise nonnegative by the maximum principle, so the logarithmic derivative of the determinant is nonnegative. Dividing by $\det L_0$ gives the result.
\end{proof}

\subsection{A determinant estimate}
The largest bounds for the cost of cutting a tripod occur when nearly all the mass is on two legs. In this case two directions account for a substantial part of the trace. We keep these directions in the determinant estimate.

\begin{lemma}\label{lem:det}
For a segment, $R_Q\le e^2$. For a tripod let $R_0$ denote the determinant before the adjustment, using the same masses. Then $R_Q\le1.00622 R_0$ and $R_0<3.15$. If two nonempty open legs of a tripod have combined mass fraction $S$, then
\[
                      R_0\le 2.5228\,e^{.34(1-S)}.
\]
\end{lemma}
\begin{proof}
Put $K=D^{1/2}L_0^{-1}D^{1/2}$. On a segment each diagonal entry of $L_0^{-1}$ is at most $8/(4m)$, by parallel addition of the two resistances to ground. Thus $R_Q\le e^{\tr K}\le e^2$. For a single original center $R_Q=2$.

In what follows $K$ refers to the unadjusted network. Put $l=3.4396/3$ for the remaining tripods. At positions $s,t$ the inverse Dirichlet matrix has entry
\begin{equation}\label{eq:green}
 \frac{l}{m}\big[(1-s)(1-t)+3\,{\bf1}_{\text{same leg}}(\min(s,t)-st)\big].
\end{equation}
Indeed, grounding the center gives the interval Green function in the second term. Releasing it adds the product of the interpolation factors times the resistance $l/m$ from the center to ground.

On each open leg the conditional mass distribution has mean $\mu=p+b/2$ by the midpoint rule. Write $\sigma_i$ for its standard deviation. By~\eqref{eq:green} the contribution of leg $i$ to $\tr K$ is $lX_i(T-2\sigma_i^2)$, where $T=1+\mu-2\mu^2<1$. At the center the diagonal factor is one. Hence $R_0\le e^l<3.15$. Increasing all resistances by the factor $H_0$ multiplies $K$ by $H_0$. Shortening the selected leg then decreases the inverse Dirichlet matrix in the positive semidefinite order. Thus
\[
 R_Q/R_0\le\det(I+H_0K)/\det(I+K)\le e^{(H_0-1)\tr K}<1.00622,
\]
by applying $1+x\le e^x$ to the eigenvalue ratios.

Now select two legs, indexed by $i=1,2$, and put $r_i=X_i/S$. Let $u_i$ be the unit vector proportional to the square roots of the masses on open leg $i$, extended by zero elsewhere. For independent positions $s,t$ on this leg,
\[
                  \mathbb E\min(s,t)\ge\mu-\sigma_i/\sqrt3 .
\]
Indeed, for the increasing quantile function $Q_i$ the expectation is $\int_0^1 2(1-y)Q_i(y)\,dy$. Subtract $\mu$ and apply Cauchy--Schwarz to $1-2y$ and $Q_i(y)-\mu$.

Set $u=\sqrt{r_1}u_1+\sqrt{r_2}u_2$, and let $v$ complete it to an orthonormal basis of this plane. With $A=(1-\mu)^2$ and $B_0=3\mu(1-\mu)$ we have $T=A+B_0$. Formula~\eqref{eq:green} gives
\begin{align*}
 \sum_{i=1}^2 u_i^{\mathsf T}Ku_i
 &\ge lS\Big(T-\sqrt3\sum_i r_i\sigma_i\Big),\\
 u^{\mathsf T}Ku
 &\ge lS\Big(A+\sum_i r_i^2(B_0-\sqrt3\sigma_i)\Big).
\end{align*}
Use Hadamard's inequality in a basis beginning with $u,v$. For their two diagonal entries of $K$ use the tangent bound
\[
 \log(1+x)\le (1-z)x-z-\log(1-z)
\]
with $z=a+h,a$, respectively, where $a=.232$, $h=.127$. Use $z=0$ elsewhere. Since
\[
 2\sigma_i^2-\sqrt3(a+hr_i)\sigma_i\ge-\tfrac38(a+hr_i)^2,
\]
we obtain
\[
 R_0\le\frac{\exp\{l(1-S+S(T-P))-2a-h\}}{(1-a-h)(1-a)},
\quad
 P=aT+h(A+B_0/2)-\tfrac38(a+h/2)^2.
\]
Indeed, the tangent bounds subtract $a\sum_i u_i^{\mathsf T}Ku_i+h u^{\mathsf T}Ku$ from the trace, apart from the constant terms. Here we used that $hB_0\sum r_i^2-\tfrac38\sum r_i(a+hr_i)^2$ is minimized at $r_1=r_2=1/2$. Indeed its coefficient of $(r_1-1/2)^2$ is $2hB_0-\tfrac38(4ah+3h^2)>0$. Substitution gives $l(1-T+P)<.34$ and the bound at $S=1$ is less than $2.5228$.
\end{proof}

\subsection{Cutting a segment or tripod}
For a triple $F$ put $w(F)=\sqrt{\prod_{x\in F}m(x)}$, and let $F'$ be the triple after the step in $Q$.

\begin{lemma}\label{lem:cuts}
For the paths in Lemma~\ref{lem:climb},
\[
           R_Q\,\frac{w(F)}{w(F')\Pr[J\subseteq T_Q]}\le48.4 .
\]
\end{lemma}
\begin{proof}
Write $K_0$ for the quotient following $R_Q$. A segment is cut once. In a tripod one leg remains intact and the other two are cut once each. Forest weights are proportional to the product of deleted resistances. Thus the probability that a given leg remains intact is proportional to its reciprocal total resistance, and the cuts are independent uniform points on the cut legs.

Write $x,y,z$ for masses of moving vertices divided by $m$, and $X,Y,Z$ for open leg mass fractions. On a leg of mass fraction $X$, the position $s$ of a vertex of mass fraction $x$ satisfies
\[
 s\ge p+\frac{bx}{2X}\ge d\sqrt{x/X},\qquad
 1-s\ge f\sqrt{x/X},\qquad
 d=\sqrt{2pb},\quad f=\sqrt{2(1-p-b)b}.
\]
The gap between two such vertices is at least $b(x+y)/(2X)\ge b\sqrt{xy}/X$. For a segment take $X=1$. Each end receives half the mass, so $K_0\le\max\{\sqrt2/d,2/b\}\le4$, and $4e^2<48.4$.

For a tripod prescribe the leg used to leave the center as intact, or any used leg if all paths go directly to their ends. A vertex starting at the center counts as direct on the intact leg. In the following estimates write $K_1$ for the bound on $K_0$ obtained by charging a factor of three for the prescription, as in the unadjusted tripod. In an adjusted tripod multiply this bound by $1.04/1.12$ if the selected leg is prescribed intact, and by $1.04$ otherwise. Indeed the three relative probabilities are $1.12,1,1$ and the conditional cut positions are unchanged. Each moving vertex contributes at most $\sqrt{x/\lambda_i}$ to the weight ratio when sent to end $i$.

\smallskip
\noindent\emph{Cases with $K_1<14.68$.}
For one moving vertex at most one cut is constrained, giving $K_1\le6/\min(d,f)$. For two vertices on the same leg separated by a cut, the direct end receives at least $(1+X)m/4$, so $K_1\le12X/(b\sqrt{1+X})$. If one starts at the center or on the intact leg and the other goes directly to its end, $K_1\le12\sqrt{xZ}/d\le6/d$, where $x$ is its mass fraction. For three direct paths, $\prod_i\lambda_i\ge1/32$ by~\eqref{eq:transfer}. Thus $K_1\le3\sqrt{32xYZ}/d^2$, where $x$ starts on the intact leg and $xYZ\le1/27$. All these bounds are below $14.68$, so $R_QK_0<3.15\cdot1.00622\cdot1.04\cdot14.68<48.4$.

\smallskip
\noindent\emph{Two occupied open legs.}
In the remaining cases the two cut legs have mass fractions $X,Z$. Put $S=X+Z$ and $t=X/S$. We retain the dependence on $S$ in both estimates.

For two moving vertices let $z$ go directly on a cut leg and let $x$ be the other. Before adjustment the probability is at least $df\sqrt{xz/(XZ)}/3$, since $x$ travels through the center. Hence
\[
 K_1\le\frac{12}{df}\sqrt{\frac{XZ}{1+Z}}
 \le\frac{12}{df}(\sqrt{1+S}-1)
 <20.527\, L(S),\qquad
 L(S)=\frac{\sqrt{1+S}-1}{\sqrt2-1}.
\]
Indeed $Z(S-Z)/(1+Z)$ is largest at $Z=\sqrt{1+S}-1$.

For three moving vertices a cut separates $x,y$ on one leg and $z$ goes directly on the other. The two direct ends receive fractions at least $(1+X)/4$ and $(1+Z)/4$. Thus, writing $t=X/S$,
\[
 K_1\le\frac{24X\sqrt Z}{bd\sqrt{(1+X)(1+Z)}}
 \le\frac{24}{bd}\frac{2S^{3/2}}{1+S}\sqrt{\frac{t^2(1-t)}{(1+t)(2-t)}}<20.527 L(S) .
\]
For the middle inequality use
\[
 \frac{(1+St)(1+S-St)}{(1+t)(2-t)}\ge\frac{(1+S)^2}{4}.
\]
Indeed the ratio decreases with $t(1-t)$, so its minimum is $(2+S)^2/9$. Also $2S^{3/2}/(1+S)\le S\le L(S)$. For the last, the fraction is at most $.06673$. Indeed, putting $y=t-.6784$ gives
\[
 .06673(1+t)(2-t)-t^2(1-t)
 \ge .000009+.000070416y+.29y^2>0.
\]

By Lemma~\ref{lem:det}, $R_0K_1\le51.786 F_*(S)$, where $F_*(S)=e^{.34(1-S)}L(S)$ is increasing on $[0,1]$ by differentiation. Without adjustment $S\le .88$, so $F_*(S)<.934$. If the selected leg is intact, use $F_*(1)=1$. The respective bounds on $R_QK_0$ are
\[
 51.786\cdot .934<48.4,\qquad
 51.786\cdot1.00622\cdot1.04/1.12<48.4 .
\]

Finally suppose the selected leg is cut. For $S\le .8$ use $F_*(.8)<.883$. Otherwise $\min(t,1-t)\le .15$. For fixed $t$, each of the two original bounds on $K_1$ in terms of $X,Z$, multiplied by $e^{.34(1-S)}$, increases with $S$. Indeed their logarithmic derivatives are at least $1/(2S)-.34$. At $S=1$ we have
\[
 \frac{\sqrt{t(1-t)/(2-t)}}{\sqrt2-1}<.88,
 \qquad
 \frac{t^2(1-t)}{(1+t)(2-t)}<.88^2\cdot .06673.
\]
Both left sides take their maximum on $[0,.15]\cup[.85,1]$ at $.85$, by differentiation. Thus in either case $R_QK_0\le51.786\cdot .883\cdot1.00622\cdot1.04<48.4$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:area}}
Multiply the conditional probabilities in Lemma~\ref{lem:local} and apply Lemmas~\ref{lem:area} and~\ref{lem:cuts}. The mass ratios telescope because the mass of each new end is taken at the time its own piece is processed, or at the end of elimination for an outer vertex. For a routing of $d$ steps we get
\[
                  \Delta_f\ge (48.4)^{-d}\,w(f)/w(B).
\]
After cancelling common vertices, each numerator mass is at least $12$ and each denominator mass is at most $16(n-3)$. In fact, if $k$ masses remain on each side, the arithmetic-geometric mean inequality gives
\[
 \frac{w(f)}{w(B)}\ge\left(\frac{12k}{16(n-3)}\right)^{k/2}\ge n^{-3/2}
                    \qquad(1\le k\le3).
\]
Since $2^d\le n-2$ by~\eqref{eq:depth} and $48.4<2^{5.597}$, the doubled area is at least $n^{-7.097}$.

Finally eliminate the inserted centers. Each has three neighbors forming an original face, so this only increases existing weights and preserves the positions of all original vertices. Eliminating all remaining interior vertices gives the same boundary network as in Lemma~\ref{lem:elim}, since minimizing the energy is independent of elimination order. Thus the sum of its three degrees is at most $16N$, and the sum of its edge weights is at most $8N$. Dropping any contributions on the outer edges from the inserted centers can only reduce this bound. This proves the theorem.\hfill$\square$

\section{Lifting and rounding}\label{sec:round}

\subsection{The slopes}
Put $q=7.097$, $\delta=n^{-q}$ and $M=8n$. We work with sufficiently large $n$ throughout the rounding argument. Increasing the constant in Theorem~\ref{thm:main} covers the remaining cases. Use the drawing of the original triangulation given by Theorem~\ref{thm:area}.
Write $[s,t]=\det(s,t)$ for planar vectors. By Maxwell--Cremona lifting \cite{Max64,Cre72,RRS11}, we can assign affine functions $A_f:\R^2\to\R$ to the bounded faces as follows. For an oriented interior edge $uv$ with faces $f$ on its left and $g$ on its right, require
\begin{equation}\label{eq:lift}
 A_g(z)-A_f(z)=-c_{uv}[p_v-p_u,z-p_u].
\end{equation}
For completeness, the sum of these increments around each interior vertex is zero by \eqref{eq:tutte}. Such cycles generate the cycle space of the bounded-face dual graph, so the affine functions are well-defined upon fixing one of them. They agree along shared edges and give a continuous piecewise affine height $h$ on $\Omega$. Subtract a common affine function so that $h(a_i)=0$ at the three outer vertices (using $h(x)$ as shorthand for $h(p_x)$). Equation~\eqref{eq:lift} makes every interior bend strictly convex.

For $i\ne j$ let $C_{ij}$ be the conductance between $a_i$ and $a_j$ after eliminating the interior, with outer edges omitted. The plane on the face incident to the side $a_i a_j$ is
\[
                         h=-C_{ij}\lambda_k,
\]
where $\lambda_k$ is the barycentric coordinate at the remaining corner. Indeed, compare this plane with the plane on side $a_i a_k$ by summing~\eqref{eq:lift} around $a_i$ and evaluating at $a_k$. The absolute difference is $\sum_{x\notin B}c_{a_i x}\lambda_j(p_x)$, taking missing weights to be zero. This is the current into $a_i$ at boundary voltages $\mathbf1_{a_j}$, hence equals $C_{ij}$. The sign follows by convexity.

Set $z=h/M$. Thus $-1+3/n\le z\le0$, by the supporting planes along the sides. Let $g_f$ be the gradient of $z$ on face $f$. Along horizontal lines the slopes are nondecreasing, hence belong to $[-C_{02}/M,C_{12}/M]$ by the two boundary planes. Similarly the vertical slopes belong to $[-C_{01}/M,C_{12}/M]$. Since $\sum C_{ij}\le8(n-3)$, summing over unordered pairs, we obtain
\begin{equation}\label{eq:grad}
               \|g_f\|_\infty\le1,\qquad
               \|g_f-g_{f'}\|_\infty\le1
\end{equation}
for any two faces.

\subsection{Short edges}
Call an edge \defn{short} if its length in the drawing is less than
\[
                    s=\sqrt{\delta/n}.
\]
The short edges form a forest. Indeed a simple cycle of $k$ such edges encloses at least $k-2$ faces, of total area at least $(k-2)\delta/2$. For $k=3$ its area is less than $s^2/2<\delta/2$. For $k\ge4$ its bounding rectangle has sides $a,b$ with $2(a+b)<\sqrt2\,ks$. Its area is therefore less than $k^2s^2/8\le(k-2)\delta/2$. No short path joins distinct outer vertices, since $ns<1$.

Root each tree at its outer vertex if present, and arbitrarily otherwise. Include isolated vertices. For each nonroot $v$ let $g_v$ be the gradient on either face incident to its parent edge, chosen once and for all. Put $g_v=0$ at a root.

\subsection{How much error is allowed?}
Put
\begin{equation}\label{eq:tolerances}
 E=\frac{s\delta}{20M}=\frac1{160}n^{-12.1455},
 \qquad \eta=\frac{\delta^2}{4M}=\frac1{32}n^{-15.194}.
\end{equation}
Keep the three outer vertices fixed. For the perturbed points $(p_v+d_v,z_v+e_v)$ require
\begin{align}
 \|d_v\|_\infty&\le E,\qquad
 |e_v-g_f\cdot d_v|\le E
                     &&\text{for every face }f,\label{eq:err}\\
 |e_v-e_u-g_v\cdot(d_v-d_u)|&\le\eta
                     &&\text{for every parent edge }uv.\label{eq:parent}
\end{align}
The second estimate controls the change in height along a short edge after subtracting the slope of an incident face.

\begin{lemma}\label{lem:round}
Under \eqref{eq:err} and \eqref{eq:parent} the perturbed points give a convex realization.
\end{lemma}
\begin{proof}
Each projected doubled area changes by at most $10E<.01\delta$, by bilinearity. Thus the perturbed drawing still triangulates the outer triangle. Indeed all orientations are positive, and the sum of the winding numbers of the oriented face boundaries is the winding number of the fixed outer triangle, since internal edges cancel. This gives coverage with multiplicity one off the edges. At an interior vertex the incident triangles wind at least once, hence exactly once by the same count, so the drawing is locally one-to-one there as well.

Consider adjacent faces $f=uvw$ and $g=vux$ of original doubled areas $A,B$ and new doubled areas $A',B'$. If $uv$ is short choose $u$ as parent and $f$ as the designated face, reversing the orientation convention if necessary. Subtract the old plane of $f$ from all heights. Before perturbation only $x$ has nonzero height, namely $c_{uv} B/M$ by~\eqref{eq:lift}. The new heights differ from these values by $r_i=e_i-g_f\cdot d_i$. Expanding the spatial determinant along its height column after subtracting the row of $u$ gives a main term of magnitude
\[
                   c_{uv} A' B/M\ \ge\ .99 AB/M .
\]
The absolute error is at most
\begin{equation}\label{eq:error}
                2E(A'+B')+D'|r_v-r_u|,
\end{equation}
where $D'$ is the unsigned doubled projected area of $uwx$ after perturbation.

For a short edge $D'\le1$ and the last factor is bounded by~\eqref{eq:parent}. Otherwise the new edge length is at least $.99s$. Resolving the vectors from $u$ to $w,x$ parallel and perpendicular to this edge gives
\[
                 D'\le \frac{\sqrt2}{.99s}(A'+B').
\]
In either case \eqref{eq:error}, divided by $AB/M$, is bounded above by
\[
 \frac{4.04 EM}{\delta}
    +\max\left\{\frac{\eta M}{\delta^2},
                       \frac{6 EM}{s\delta}\right\}
 \ <\ .99
\]
by~\eqref{eq:tolerances}. Thus every bend remains strictly convex. Restricting to line segments shows that the entire surface is convex. Its interior lies strictly below the horizontal boundary plane by convexity and nonaffinity. Each lower facet is exactly one triangle, since a larger region of contact would cross an edge with a strict bend. The outer triangle closes the polytope.
\end{proof}

\subsection{Rounding along the forest}
We need to control accumulated errors along paths in the forest. With a common tolerance at all vertices the following argument would lose a factor of $\log n$. Instead, we require more precision at vertices with two large subtrees.

Fix $0<\tau<\min\{1/2,\alpha-12.1455\}$. At each nonleaf mark one child of largest subtree size. Let $b_v$ be the largest subtree size among the unmarked children of $v$, or one if there are none. Put
\[
                \varepsilon_v=c_0 E b_v^{-\tau},
\]
where $c_0>0$ is a sufficiently small constant depending only on $\tau$. We will use
\begin{equation}\label{eq:budget}
            \sum_v \varepsilon_v^{-2}=O(n/E^2).
\end{equation}
Indeed, for $k\ge2$, retain just the vertices whose subtrees contain at least $k$ vertices. The resulting forest has at most $n/k$ leaves since their original subtrees are disjoint. Thus at most $n/k$ vertices have two or more retained children. These are precisely the vertices with $b_v\ge k$. Summing over dyadic intervals gives $\sum_v b_v^{2\tau}=O(n)$.

Process each tree from its root to its leaves. Write $A_v=0$ at a root and $A_v=e_u-g_v\cdot d_u$ if $u$ is the parent of $v$. Suppose we can choose, in any prescribed closed quadrant for $d_v$,
\begin{equation}\label{eq:choice}
 \|d_v\|_\infty\le\varepsilon_v,\qquad
 e_v=A_v+g_v\cdot d_v+\xi_v,\qquad |\xi_v|\le\eta .
\end{equation}
Outer roots remain fixed. This gives~\eqref{eq:parent} immediately.

At a nonleaf $v$ choose the quadrant so that $(g_v-g_w)\cdot d_v$ opposes $A_v$ for the marked child $w$. For every child $u$,
\[
                 A_u=A_v+(g_v-g_u)\cdot d_v+\xi_v .
\]
By~\eqref{eq:grad}, $|A_w|\le\max\{|A_v|,2c_0E\}+\eta$. For an unmarked child the increase is at most $2\varepsilon_v+\eta$. Along any path the subtree sizes at successive unmarked children decrease by a factor of at least two. Each such size is at most the corresponding $b_v$. Consequently
\[
 |e_v-g_f\cdot d_v|\le
      4c_0 E+\frac{2c_0 E}{1-2^{-\tau}}+n\eta\le E ,
\]
since $n\eta=o(E)$. This proves~\eqref{eq:err}.

Let $H=\lceil n^\alpha\rceil$, $K=\lceil n^\beta\rceil$ and $V=\lceil C_1n^\gamma\rceil$, for a sufficiently large constant $C_1$. We have $\min_v H\varepsilon_v\to\infty$ by the choice of $\tau$. If $V\eta\ge1/2$, round the two horizontal coordinates with meshes $1/H,1/K$ in the prescribed directions, then round $z_v+A_v+g_v\cdot d_v$ to the nearest multiple of $1/V$. This gives~\eqref{eq:choice}. Scaling and translating gives the claimed box, since the coordinates before scaling are bounded. This proves the theorem for $\gamma\ge15.194$.

\section{Reducing the height}\label{sec:shear}
Suppose $\rho=V\eta<1/2$ and $\alpha+\beta+\gamma\ge40.485$. The relevant quantity is now the product of the three side lengths. In fact,
\begin{equation}\label{eq:volume}
          \frac{n}{\eta E^2}=32\cdot160^2\,n^{40.485}.
\end{equation}
We choose one shear that allows us to meet the vertical tolerance at every vertex.

\begin{lemma}\label{lem:net}
There are integers $0\le a<H$, $0\le b<K$ with the following property. For each vertex $v$ put
\[
          U_v=(a+Vg_{v,1})/H,\qquad W_v=(b+Vg_{v,2})/K .
\]
In every closed axis-parallel rectangle of side lengths $\varepsilon_v H,\varepsilon_v K$, and for every $\theta\in\R$, there is an integer point $(i,j)$ such that
\[
                    \|iU_v+jW_v-\theta\|_{\R/\Z}\le \rho .
\]
Here $\|\cdot\|_{\R/\Z}$ denotes distance to the nearest integer.
\end{lemma}
\begin{proof}
Choose $a,b$ independently and uniformly. Fix $v$ and put $T_1=\varepsilon_v H/2$, $T_2=\varepsilon_v K/2$. For each integer $1\le r\le 2/\rho$ the probability that
\[
          \|rU_v\|_{\R/\Z}\le 2/T_1,\qquad
          \|rW_v\|_{\R/\Z}\le 2/T_2
\]
is at most $(4/T_1+r/H)(4/T_2+r/K)=O(1/(T_1T_2))$. Indeed the first residue is uniform on a translated grid of spacing $\gcd(r,H)/H$, and similarly for the second. Also $r\varepsilon_v=O(E/(V\eta))=o(1)$ since $\gamma\ge13.495$. Summing over $r$ and $v$ gives a failure probability of at most
\[
 O\left(\frac{\sum_v\varepsilon_v^{-2}}{HKV\eta}\right)
      =O\left(\frac{n}{HKV\eta E^2}\right)<1
\]
by~\eqref{eq:budget} and~\eqref{eq:volume}, for sufficiently large $C_1$.

Fix a pair avoiding all these events. For each $v$ consider the lattice
\[
 \Lambda=\left\{\left(\frac i{T_1},\frac j{T_2},\frac{iU_v+jW_v-k}{\rho}\right):
                   i,j,k\in\Z\right\}.
\]
Its dual consists of $(T_1(p-rU_v),T_2(q-rW_v),\rho r)$ for integers $p,q,r$. Every nonzero dual vector has length at least two, since $T_1,T_2\ge2$ and we excluded all short vectors with $r\ne0$.

For completeness, if the shortest nonzero dual vector has length $l$, every point in space is within $\sqrt{37}/(6l)$ of the lattice. Indeed, choose a shortest dual vector and go to the nearest lattice layer perpendicular to it, traveling at most $1/(2l)$ since the vector is primitive. The dual of the lattice within the layer is the orthogonal projection of the dual lattice, as follows by extending the primitive vector to a dual basis. Its shortest length is at least $\sqrt3\,l/2$, since one may subtract a multiple of the original vector to make the parallel component at most $l/2$. Iterating in dimensions two and one gives squared distance at most $(1+4/3+16/9)/(4l^2)$.

Here the distance is less than one. Apply this to the rectangle center scaled by $1/T_1,1/T_2$ and third coordinate $\theta/\rho$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}}
Choose $a,b$ as in Lemma~\ref{lem:net}. Apply the shear
\[
                   (x,y,z)\longmapsto(x,y,z+(ax+by)/V).
\]
We describe the perturbation before shearing. For each interior vertex $v$ choose $(i,j)$ in the rectangle of Lemma~\ref{lem:net} in the prescribed quadrant based at $(H p_{v,1},K p_{v,2})$. Set $d_v=(i/H,j/K)-p_v$. Requiring the sheared height to be an integer multiple of $1/V$ amounts to approximating
\[
      \theta=V(g_v\cdot p_v-z_v-A_v)
      \quad\text{by}\quad
      (a+Vg_{v,1})\,i/H+(b+Vg_{v,2})\,j/K\pmod1 .
\]
The lemma gives an error at most $\rho$, exactly what is needed in~\eqref{eq:choice}. Leave the outer vertices fixed before the shear. Their sheared heights are already on the grid.

Scale by $H,K,V$. The horizontal coordinates lie in $[0,H]\times[0,K]$ and the last coordinate is $Vz'_v+ax'_v+by'_v$, with primes denoting perturbed coordinates. This is $O(V)$ since $H\le K\le V$ and the perturbed heights are bounded. An integer translation makes all coordinates nonnegative.

All choices can be made in polynomial time for fixed rational exponents. Choose rational $\tau$ and $c_0$. Find a Schnyder wood and test centers by counting sector sizes. The masses have denominators dividing $12^{O(\log n)}$, by~\eqref{eq:transfer} and~\eqref{eq:depth}. Thus the resistances have $O(\log n)$ bits. Exact rational linear algebra gives the drawing and lifting in polynomial bit complexity. For the rounding, try all pairs $a,b$ and all grid points in each prescribed rectangle until~\eqref{eq:choice} holds, abandoning a pair if a vertex fails. Lemma~\ref{lem:net} guarantees a pair that works for every target, independently of earlier choices. All tolerance comparisons reduce to rational comparisons by raising to fixed powers. The accumulated errors have polynomial bit length since the coordinates chosen at each step are grid points before undoing the shear. One may double $C_1$ until successful. For bounded $n$ one can also search successively larger integer cubes and check the facets directly. This completes the proof.\hfill$\square$

\section{A lower bound for stacked triangulations}\label{sec:lower}

For general polytopes a large polygonal face gives a lower bound of order $n^{3/2}$ on the cube side, see~\cite{RRS07}. Here all faces are triangles. We use instead the many triangular sections of a realization $P$ of $G_n$. We group nearby sections and follow their three corners separately. The key observation is that the three resulting integer normals at a middle section cannot all be parallel.

For comparison, the minimum square side for a planar straight-line grid drawing of the same graph $G_n$ is $\Theta(n)$. The linear upper bound follows from de Fraysseix, Pach and Pollack~\cite{FPP90} or Schnyder~\cite{Sch90}, see also Pak and Wilson~\cite[Section~6.2]{PW17}. For the lower bound, see the nested triangles construction in Dolev, Leighton and Trickey~\cite[proof of Theorem~3, Fig.~6]{DLT84}, who credit Valiant~\cite{Val81} for the earlier layout bound. Indeed, the disjoint triangles on consecutive triples below, together with the edges joining corresponding vertices of successive triples, form their nested triangles graph. Whatever the outer face, at least half the triangles form a nested chain. Each strict inclusion increases both coordinate ranges by at least two on the integer grid. In three dimensions we will use the same triangles as plane sections.

\subsection{Nested sections}
Write $p_i$ for the vertex corresponding to $i$. Take the disjoint triples
\[
              (p_{3j+2},p_{3j+3},p_{3j+4}),\qquad
              j\ge0,\quad 3j+4<n,
\]
and let $S_j$ be their convex hulls. Their number is $n/3+O(1)$. Each is a plane section of $P$. Indeed its three sides are edges, and the intersection of a plane through the triangle with $P$ cannot extend past any side. To see this, restrict a supporting functional exposing that edge to the plane. There is no other vertex in this plane. The earlier and later vertices form two connected sets without edges between them. They lie on opposite sides, since the triangle is separating and hence is not a facet. Equivalently, if it were a facet, the graph left after deleting the vertices of this facet would be connected, by increasing a linear functional away from the facet.

The sections cut off nested portions containing $p_1$, called the initial caps. Indeed the cap at $S_j$ is the convex hull of the vertices up to and including this triple, since the cut introduces no new vertices. The same description holds in reverse for the terminal caps. Both have volume at least $1/6$ by integrality.

\subsection{Normalizing a group of sections}
Use the initial caps up to volume $V/2$ and the terminal caps for the remaining sections, reversing their order. In each list, group the sections by cap volumes in
\[
                  [s,(1+\varepsilon)s),\qquad s=(1+\varepsilon)^j/6,
                  \qquad j=0,1,\ldots,
\]
where $\varepsilon>0$ is a sufficiently small absolute constant. Throughout a group the cap volumes lie between $s$ and $V/2$. We refer to the increasing direction in this list as forward.

\begin{lemma}\label{lem:chart}
For each nonempty group there are affine coordinates $(x,t)\in\R^2\times\R$, with inverse map $p=Mq+p_*$ for $q=(x_1,x_2,t)^{\mathsf T}$, such that
\begin{equation}\label{eq:matrix}
                 |\det M|\asymp s,\qquad \|M\|\ll D.
\end{equation}
In these coordinates the first section is a fixed equilateral triangle $T$ centered at zero in $t=0$, with circumradius one. Every section in the group has one vertex within $O(\varepsilon)$ of each corner of $T$. Its plane has equation $t=\ell(x)$ with $|\nabla\ell|\ll\varepsilon$, with the forward side above the plane.
\end{lemma}

\begin{proof}
Map the first section to $T$, taking positive heights forward. Scale heights so the greatest depths $a,b$ on the negative and positive sides have $\min(a,b)=1$. A shear fixing the section puts a lowest point on the vertical axis. Write the extreme points as
\[
                        U=(0,-a),\qquad W=(bw,b).
\]
The segment $UW$ meets $T$, so $|w|\le 1/a+1/b\le2$. For $t\ge0$ the segment from $(x,t)\in P$ to $U$ gives $|x|\le1+t/a$. For $t\le0$ the segment to $W$ gives $|x|\le1+|t|/b+|t|\,|w|$. Thus the side of depth one has bounded volume. Both sides contain cones of volume at least $\operatorname{area}(T)/3$. Since the initial side is the smaller by volume in the chosen order, its normalized volume is bounded above and below by absolute positive constants. This proves the determinant estimate. The triangle and the segment from $0$ to $(0,-1)$ lie in the normalized body. Their inverse images give the norm bound in~\eqref{eq:matrix}.

The portion between the first and last sections has normalized volume $O(\varepsilon)$. Every point $q$ of a later section forms a pyramid with base $T$ contained in this portion, so $0\le t(q)\ll\varepsilon$. Its horizontal projection lies in $(1+O(\varepsilon))T$ by projection from $U$. The point $W$ lies beyond each section since $b\ge1$ and the entire added portion has height $O(\varepsilon)$ by the same pyramid argument. The segments from the corners of $T$ to $W$ thus meet the section within $O(\varepsilon)$ of the corresponding corners.

Consequently each corner has a section vertex within $O(\varepsilon)$ of it. Indeed the corresponding affine barycentric coordinate on $T$ attains at least $1-O(\varepsilon)$ somewhere on the projected section, hence also at a vertex, and the other coordinates are at least $-O(\varepsilon)$. The three resulting vertices are distinct. Their positions give the asserted slope bound. The side containing $W$ is above the plane, since $|w|\le2$.
\end{proof}
\subsection{The three sequences}
Within a group, order the vertices by section and match them to the three corners of $T$ as in Lemma~\ref{lem:chart}. This gives three sequences, each containing one vertex from every section. We do not need to assume that matched vertices are adjacent.

\begin{lemma}\label{lem:variation}
For any one sequence $q_i=(x_i,t_i)$ the heights are strictly increasing. Put
\[
                h_i=t_{i+1}-t_i,\qquad v_i=(x_{i+1}-x_i)/h_i .
\]
Then $\sum_i h_i\ll1$, $|v_i|\ll1$ and $\sum_i |v_i-v_{i-1}|\ll1$, with sums over the indices for which the terms are defined.
\end{lemma}
\begin{proof}
Fix the corner and choose a horizontal unit vector $u$ strictly inside its outward normal cone in $T$. This means that the vector has strictly negative scalar product with both outgoing side directions. At the corresponding vertex $q_i$ of each section we then have, for this $u$,
\begin{equation}\label{eq:wedge}
 u\cdot(x-x_i)\le -c|x-x_i|+K|t-t_i|\qquad ((x,t)\in P)
\end{equation}
for absolute $c,K>0$. We give the details. In the section itself the bound holds with $K=0$ and a uniform positive $c$, by closeness to $T$. Write $F_i(x,t)=t-\ell_i(x)$ for its defining affine form. For $q=(x,t)$ off the plane, take $Z=U$ or $W$ on the opposite side. The vector
\[
        q-q_i+\frac{|F_i(q)|}{|F_i(Z)|}(Z-q_i)
\]
is a positive multiple of the direction from $q_i$ to a section point, or zero. Since $|Z-q_i|\ll |F_i(Z)|$ by the proof of Lemma~\ref{lem:chart}, the planar estimate gives an error $O(|F_i(q)|)$. Absorb the term $O(\varepsilon)|x-x_i|$ by decreasing $c$. This proves~\eqref{eq:wedge}.

Apply~\eqref{eq:wedge} in both directions between successive vertices and add. We get $|x_{i+1}-x_i|\ll |t_{i+1}-t_i|$. As $q_{i+1}$ lies strictly forward of the preceding section and $|\nabla\ell_i|\ll\varepsilon$, it follows that $h_i>0$. The sum of the $h_i$ is bounded by the height range.

Now apply~\eqref{eq:wedge} to the point of $[q_{i-1},q_{i+1}]$ at height $t_i$. Its horizontal displacement from $x_i$ equals
\[
             \frac{h_{i-1}h_i}{h_{i-1}+h_i}(v_i-v_{i-1}).
\]
Consequently $u\cdot(v_i-v_{i-1})\le-c|v_i-v_{i-1}|$. Summation proves the last assertion.
\end{proof}

\subsection{The integer obstruction}
In each sequence write $N_i$ for the cross product of the two successive differences in the sequence at index $i$ in the original coordinates, and $N'_i$ for the corresponding vector in normalized coordinates. No three vertices are collinear. By Lemma~\ref{lem:variation},
\[
 |N'_i|\ll h_{i-1}h_i|v_i-v_{i-1}|,\qquad
                  \sum_i |N'_i|^{1/3}\ll1,
\]
where the second bound follows by H\"older's inequality.

At each internal index $i$, the three integer normals $N_i$ cannot all be parallel. Otherwise some nonzero linear functional would be constant on each of the three triples separately. Its maximum over the vertices of these three sections would be the same on each section. The segment from an earlier maximizer to a later one meets the middle triangle at a maximizer. This point is on a vertex or an edge of the middle triangle, since the functional cannot be constant on all nine vertices. This contradicts the face property, as the endpoints of the segment are outside that face.

Choose two independent normals and denote them by $N,\widetilde N$. The cross product transformation rule gives
\[
 N'=\frac{M^{\mathsf T}N}{\det M},\qquad
 N'\times\widetilde N'=\frac{M^{-1}(N\times\widetilde N)}{\det M}.
\]
Since $N\times\widetilde N$ is a nonzero integer vector, we obtain
\[
             |N'|\,|\widetilde N'|\ge\frac{1}{\|M\|\,|\det M|}\gg \frac1{sD}.
\]
At least one normalized normal at every internal index has length $\gg(sD)^{-1/2}$. Summing the cube roots over all three sequences gives $O(1+(sD)^{1/6})$ sections in this group. Since $s\ge1/6$ and $D\ge1$, the additive constant can be absorbed. The estimates sum geometrically over both lists, giving $n\ll(VD)^{1/6}$. In a cube of side $H$ we have $V\le H^3$ and $D\le\sqrt3 H$, whence $H=\Omega(n^{3/2})$.

\subsection{A matching realization}
Choose $n-1$ distinct relatively prime pairs of positive integers $(a_i,b_i)$ with both entries at most $\lceil 2\sqrt n\rceil$. This is possible since the fraction of pairs with a common divisor greater than one is at most $\sum_{d\ge2}d^{-2}<3/4$. Order them by strictly decreasing $a_i/b_i$. Put
\[
 R_1=1,\quad z_1=0,\qquad R_{i+1}=R_i+a_i,\quad z_{i+1}=z_i+b_i.
\]
The points $(z_i,R_i)$ form a strictly concave increasing polygonal chain. For the horizontal coordinates we use the periodic sequence
\[
        r_1=(1,0),\quad r_2=(0,1),\quad r_3=(-1,-1),\qquad r_{i+3}=r_i .
\]
We claim that $p_i=(R_i r_i,z_i)$ give the desired vertices. The coordinate ranges are $O(n^{3/2})$, so it suffices to verify the facets.

For $1\le i\le n-3$, let the line through $(z_i,R_i)$ and $(z_{i+3},R_{i+3})$ meet $R=0$ at $z=t$. We have $t<0$ by concavity and $R_1>0$. Set $f_j=(z_j-t)/R_j$. Then
\[
        0<f_{i+1}, f_{i+2}< f_i=f_{i+3}< f_j
              \quad\text{for }j\notin[i,i+3].
\]
This follows by comparing the chain with the chord and its extensions. For $k=i+1$ or $i+2$ choose the planar linear functional $u$ satisfying $u(r_i)=f_i$, $u(r_k)=f_k$. Its value on the third direction is negative. It follows that
\[
                       u(x)\le z-t
\]
holds at all vertices, with equality precisely at $p_i,p_k,p_{i+3}$. This gives $2(n-3)$ triangular facets.

For the first and last triples use the plane $z=t+u(x)$ through the three points. Since the three directions sum to zero, $t$ is the weighted mean of the three heights with weights $1/R_j$. In particular $t\ge0$. For this $t$ the sequence $(z_j-t)/R_j$ is strictly increasing, since $z_j/R_j$ is strictly increasing by concavity and $-t/R_j$ is nondecreasing. Comparing vertices with the point on the same ray direction in the triple shows that the first plane supports from below and the last from above. This gives the remaining two facets. We have exhibited $2n-4$ triangular facets, the maximum possible, and their edges give exactly $G_n$. This proves Theorem~\ref{thm:lower}.\hfill$\square$

\section{Final remarks}
\subsection{Simple polytopes}\label{sec:dual}
A $3$-polytope is \defn{simple} if every vertex has degree three. Combining Theorem~\ref{thm:main} with the duality theorem of Igamberdiev and Schulz~\cite{IS16} gives the following consequence.

\begin{corollary}
For each fixed $d$, every simple $3$-polytope on $n$ vertices with at most $d$ sides on each face has a combinatorially equivalent integer realization with coordinates of absolute value $O_d(n^{1+13.495(3d+9)})$.
\end{corollary}
\begin{proof}
The dual is simplicial with $m=n/2+2$ vertices by Euler's formula, and maximum degree at most $d$. Apply Theorem~\ref{thm:main} to its boundary. The resulting vertex vectors have Euclidean norm at most $R=O(m^{13.495})$. The duality theorem~\cite{IS16} gives an integer realization of the dual of this realization with coordinate bound $O_d(mR^{3d+9})$. This is the desired combinatorial type.
\end{proof}

The dependence on $d$ in this argument prevents a uniform polynomial bound for all simple polytopes. The special result of~\cite{IS16} for truncated polytopes allows unbounded face sizes.

\subsection{General polyhedral graphs}
The proof uses the triangulation hypothesis both in the Schnyder wood and in the final rounding step. If one triangulates the nonsimplicial facets of a polytope and applies Theorem~\ref{thm:main}, the resulting triangles need not be coplanar. Thus the polynomial-grid question for general $3$-polytopes \cite[Problem~3]{Zie13} is not settled by this argument.

\subsection{The exponents}
For a doubled area bound $n^{-q}$ and $M=8n$, the tolerances in~\eqref{eq:tolerances} have orders $n^{-3(q+1)/2}$ and $n^{-(2q+1)}$. Thus~\eqref{eq:volume} gives the cube exponent $5(q+1)/3$. With $q=7.097$ this is $13.495$. For prescribed $12.1455<\alpha\le\beta$, the least third exponent supplied by Theorem~\ref{thm:main} is
\[
  \max\{\beta,\min\{15.194,\,40.485-\alpha-\beta\}\}.
\]
These are sufficient bounds. In particular, the proof charges the largest possible loss at every step of a route, even though successive pieces need not have similar mass distributions.

\vskip.6cm

{\color{blue}
\noindent\textbf{AI disclaimer.}
ChatGPT-6.3 Astra Pro prepared this draft from the argument in~\cite{MS26}, which credits Claude with the original proof and formalization. The reported formal verification concerns the earlier exponent $2281$. The bounds in Theorem~\ref{thm:main} have not been formally verified.
Except for a few carefully chosen prompts,
the author made no mathematical contribution
to the paper and takes no credit for obtaining them.
}


\clearpage
{\footnotesize
\begin{thebibliography}{abcdefgh}
\setlength{\itemsep}{-2pt}

\bibitem[BP93]{BP93} Robert Burton and Robin Pemantle, Local characteristics, entropy and limit theorems for spanning trees and domino tilings via transfer-impedances, \emph{Ann. Probab.} \textbf{21} (1993), 1329--1371.

\bibitem[BS10]{BS10} Kevin Buchin and Andr\'e Schulz, On the number of spanning trees a planar graph can have, in \emph{Proc. 18th ESA}, Part I, Lecture Notes in Comput. Sci. 6346, Springer, Berlin, 2010, 110--121.

\bibitem[Cha82]{Cha82} Seth Chaiken, A combinatorial proof of the all minors matrix tree theorem, \emph{SIAM J. Algebraic Discrete Methods} \textbf{3} (1982), 319--329.

\bibitem[CGT96]{CGT96} Marek Chrobak, Michael T. Goodrich and Roberto Tamassia, Convex drawings of graphs in two and three dimensions (preliminary version), in \emph{Proc. 12th Sympos. Comput. Geom.}, ACM, New York, 1996, 319--328.

\bibitem[Cre72]{Cre72} Luigi Cremona, \emph{Le figure reciproche nella statica grafica} (in Italian), Tipografia di Giuseppe Bernardoni, Milano, 1872, 44 pp., 5 plates.

\bibitem[FPP90]{FPP90} Hubert de Fraysseix, J\'anos Pach and Richard Pollack, How to draw a planar graph on a grid, \emph{Combinatorica} \textbf{10} (1990), 41--51.

\bibitem[DG97]{DG97} Gautam Das and Michael T. Goodrich, On the complexity of optimization problems for 3-dimensional convex polyhedra and decision trees, \emph{Comput. Geom.} \textbf{8} (1997), 123--137.

\bibitem[DF25]{DF25} Giuseppe Di Battista and Fabrizio Frati, From Tutte to Floater and Gotsman: On the resolution of planar straight-line drawings and morphs, \emph{Discrete Math. Theor. Comput. Sci.} \textbf{27} (2025), no.~2, paper~6, 31~pp.

\bibitem[DLT84]{DLT84} Danny Dolev, Tom Leighton and Howard Trickey, Planar embedding of planar graphs, \emph{Adv. Comput. Res.} \textbf{2} (1984), 147--161.

\bibitem[DB13]{DB13} Florian D\"orfler and Francesco Bullo, Kron reduction of graphs with applications to electrical networks, \emph{IEEE Trans. Circuits Syst. I} \textbf{60} (2013), 150--163.

\bibitem[DS17]{DS17} Erik D. Demaine and Andr\'e Schulz, Embedding stacked polytopes on a polynomial-size grid, \emph{Discrete Comput. Geom.} \textbf{57} (2017), 782--809.

\bibitem[EG95]{EG95} Peter Eades and Patrick Garvan, Drawing stressed planar graphs in three dimensions, in \emph{Graph Drawing}, Lecture Notes in Comput. Sci. 1027, Springer, Berlin, 1995, 212--223.

\bibitem[HK92]{HK92} John E. Hopcroft and Peter J. Kahn, A paradigm for robust geometric algorithms, \emph{Algorithmica} \textbf{7} (1992), 339--380.

\bibitem[IS16]{IS16} Alexander Igamberdiev and Andr\'e Schulz, A duality transform for constructing small grid embeddings of 3d polytopes, \emph{Comput. Geom.} \textbf{56} (2016), 19--36.

\bibitem[Max64]{Max64} James Clerk Maxwell, On reciprocal figures and diagrams of forces, \emph{Philos. Mag.} (4) \textbf{27} (1864), 250--261.

\bibitem[MS26]{MS26} Marcos Mart\'in Salvador (repository maintainer), \emph{Triangulated polyhedra fit on a polynomial grid}, AI-generated proof and Lean formalization, December 23, 2026; \href{https://github.com/marcosmartinsalvador/conjecture-proofs/tree/main/conjectures/steinitz_polynomial_grid}{GitHub repository}, in particular \href{https://github.com/marcosmartinsalvador/conjecture-proofs/blob/main/conjectures/steinitz_polynomial_grid/PROOF.md}{\texttt{PROOF.md}}, \href{https://github.com/marcosmartinsalvador/conjecture-proofs/blob/main/conjectures/steinitz_polynomial_grid/Statement.lean}{\texttt{Statement.lean}} and \href{https://github.com/marcosmartinsalvador/conjecture-proofs/blob/main/conjectures/steinitz_polynomial_grid/Proof.lean}{\texttt{Proof.lean}}.

\bibitem[OS94]{OS94} Shmuel Onn and Bernd Sturmfels, A quantitative Steinitz' theorem, \emph{Beitr. Algebra Geom.} \textbf{35} (1994), 125--129.

\bibitem[Pak26]{Pak26} Igor Pak, \emph{Integer realizations of triangulations on a quasipolynomial grid}, Hexagon preprint, December 21, 2026, 11 pp.; \href{https://hexagonmath.org/abs/2612.05654}{hexagon:2612.05654}.

\bibitem[PW17]{PW17} Igor Pak and Stedman Wilson, Skyscraper polytopes and realizations of plane triangulations, \emph{J. Combin. Theory, Ser. B} \textbf{127} (2017), 82--110.

\bibitem[RG96]{RG96} J\"urgen Richter-Gebert, \emph{Realization spaces of polytopes}, Lecture Notes in Math. 1643, Springer, Berlin, 1996, 188 pp.

\bibitem[RRS07]{RRS07} Ares Rib\'o Mor, G\"unter Rote and Andr\'e Schulz, Embedding 3-polytopes on a small grid, in \emph{Proc. 23rd Annual Symposium on Computational Geometry}, ACM, 2007, 112--118.

\bibitem[RRS11]{RRS11} Ares Rib\'o Mor, G\"unter Rote and Andr\'e Schulz, Small grid embeddings of 3-polytopes, \emph{Discrete Comput. Geom.} \textbf{45} (2011), 65--87.

\bibitem[Sch89]{Sch89} Walter Schnyder, Planar graphs and poset dimension, \emph{Order} \textbf{5} (1989), 323--343.

\bibitem[Sch90]{Sch90} Walter Schnyder, Embedding planar graphs on the grid, in \emph{Proc. First SODA}, SIAM, Philadelphia, 1990, 138--148.

\bibitem[Sch11]{Sch11} Andr\'e Schulz, Drawing 3-polytopes with good vertex resolution, \emph{J. Graph Algorithms Appl.} \textbf{15} (2011), 33--52.

\bibitem[SR34]{SR34} Ernst Steinitz and Hans Rademacher, \emph{Vorlesungen \"uber die Theorie der Polyeder, unter Einschlu\ss{} der Elemente der Topologie} (in German), Springer, Berlin, 1934, 351 pp.

\bibitem[Tut63]{Tut63} William T. Tutte, How to draw a graph, \emph{Proc. London Math. Soc.} (3) \textbf{13} (1963), 743--767.

\bibitem[Val81]{Val81} Leslie G. Valiant, Universality considerations in VLSI circuits, \emph{IEEE Trans. Comput.} \textbf{30} (1981), 135--140.

\bibitem[Zie95]{Zie95} G\"unter M. Ziegler, \emph{Lectures on polytopes}, Graduate Texts in Math. 152, Springer, New York, 1995, 370 pp.

\bibitem[Zie13]{Zie13} G\"unter M. Ziegler, Ten problems in geometry, in \emph{Shaping Space} (M. Senechal, ed.), Springer, New York, 2013, 279--289 and 315--319.

\end{thebibliography}}
\end{document}